\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Bernoulli mean exceedance for two-valued weights with a small class},
pdfauthor={Robert Barritz},pdfsubject={Candidate results for Bernoulli sums with two weight classes},
pdfkeywords={Bernoulli sums, binomial tails, mean exceedance}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\Pp}{\mathbb P}\newcommand{\E}{\mathbb E}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries Bernoulli mean exceedance for two-valued weights with a small class\par}
\vspace{0.7em}
Robert Barritz\par
{\small\bfseries Prepared with substantive AI assistance\par}
\vspace{0.4em}
{\small Preprint \textperiodcentered\ Version 1 \textperiodcentered\ 3 November 2026\par}
\end{center}
\begin{abstract}
We assemble candidate mean-exceedance results for normalized two-valued
Bernoulli sums whose smaller positive weight class has at most seven
coordinates. The new case consists of seven equal exceptional weights
and any number of equal ordinary weights, with either weight order.
For common bias below one third, the strict mean-exceedance probability
is at least the bias; the non-strict form includes the endpoint.
The seven-case argument groups the middle two conditional tails by
monotonicity and reflects the other three pairs. Gaussian, binomial-tail and small-ratio estimates, together with
exact polynomial bounds, cover every ordinary multiplicity at least 128. A plateau-aware capacity
reduction and two complete exact calculations close the remaining
727,957 endpoints. Earlier one- through six-exceptional cases are
explicitly inherited at their existing candidate assurance. The common
reduction and a comparison of the compensation steps are presented
together to make those dependencies inspectable.
\end{abstract}
\noindent\textbf{Assurance status.}
The conclusions are provisional candidate results. The new finite
remainder has been checked in two separately implemented exact runs;
the new analytic argument has participating and adversarial AI
examination, while inherited inputs retain their recorded assurance.
The two exact runs share a specification and provider, so they are not
fully independent.
The scopes are recorded in the support. They have not
received complete mechanical verification or qualified human mathematical
examination sufficient to treat the whole result as established. No human
mathematical examination of this manuscript is recorded.

\section{The result and the reason for consolidation}
Let $U\sim\Bin(m,p)$ and $V\sim\Bin(n,p)$ be independent. We study
\[
 Z=aU+bV,\qquad a,b\ge0,\quad ma+nb=1,
 \qquad \E Z=p.
\]
The names exceptional and ordinary distinguish the two classes, not
their sizes or their weight order. Zero weights contribute nothing;
when $a=b$ the model is an ordinary binomial average.

\begin{theorem}[Consolidated candidate conclusion]\label{thm:union}
Let $m\in\{1,\ldots,7\}$, $n\ge1$, and $ma+nb=1$ with $a,b\ge0$.
For independent $U\sim\Bin(m,p)$ and $V\sim\Bin(n,p)$,
\begin{align}
 \Pp[aU+bV>p]&\ge p &&(0<p<1/3),\label{eq:strict}\\
 \Pp[aU+bV\ge p]&\ge p &&(0\le p\le1/3).\label{eq:weak}
\end{align}
The cases $m\le6$ are inherited from the candidate family results
identified below. The new $m=7$ argument is given here.
\end{theorem}

For two distinct positive values, class exchange gives the equivalent
description that the smaller positive class has at most seven members.
This is a union of restricted families, not an arbitrary-multiplicity
theorem. In particular, the new seven-exceptional result alone does not
replace the earlier full-family inputs. Its genuinely additional
positive unequal shapes have both class sizes at least seven and hence
at least fourteen coordinates. They are different from the author's
earlier result for at most seven total terms~\cite{sharp}.

Milojevi\'c and Sudakov~\cite{ms} conjecture the weak inequality for
arbitrary normalized positive weights on $0\le p\le1/3$. Their paper
connects it to Manickam--Mikl\'os--Singhi-type questions and proves the
weak weighted inequality for $0\le p\le10^{-46}$ using Pokrovskiy's
partial result on that problem. They credit the $p=1/n$ coupling argument to
Alon--Emek--Feldman--Tennenholtz~\cite{ms}. First Proof's isolated positive values~\cite{firstproof}
are important prior inputs; they do not by themselves give a continuous
bias interval for the present weights. In the published ALEA version,
Fokkink--Meester--Pelekis~\cite[Proposition 4.5]{fmp} gives strict
reciprocal-bias points after complementation, whereas its Theorem 4.4
uses a separated threshold. We make no first-result or worldwide
priority claim. Both required aiXiv services were searched, with partial
coverage; the original Perrin--Redside article~\cite{perrin} remains
unread. The source record preserves these limits.

The earlier family notes~\cite{k1,k2,k3,k4,k5,k6} share capacity,
propagation, reflection and quantitative tail compensation. Repeating
that framework for each multiplicity obscures what changes. Here the
common reduction is exposed once, the inherited cases are named as
inputs, and the seven-case proof uses the same central-compensation strategy,
with the \emph{middle two tails grouped by monotonicity}. The proof has four stages:
reduce real weights to capacity endpoints; explain why discarding pair
excess is too weak; retain the middle pair to close an unbounded regime;
and verify the explicitly bounded residual universe.

\subsection{The inherited candidate families}
\label{sec:inherited-cases}

The cases with fewer than seven exceptional coordinates enter as
published candidate inputs. For each $m\in\{1,\ldots,6\}$, the corresponding
Theorem~1 of~\cite{k1,k2,k3,k4,k5,k6} gives the weak mean-tail inequality
for $ma+nb=1$ throughout $0\le p\le1/3$, for every finite $n\ge1$ and
both orders of the weights. The one-exceptional statement assumes $b>0$;
its omitted $b=0$ face consists of a single weight~$1$.
The later five statements explicitly include strict exceedance for
$0<p<1/3$. This strict interior also follows from the weak interval
statement: for fixed weights and $u>p$ sufficiently close to $p$, finite
support gives $\{S\ge u\}=\{S>p\}$. The probability of this fixed event
is polynomial in $u$, so letting $u\downarrow p$ transfers the bound.
Thus the seven-exceptional case with $1\le n\le6$ follows by exchanging
the two weight classes and invoking the corresponding earlier theorem,
with seven ordinary coordinates. This exchange imposes no weight order.

Equal positive weights and the zero-weight faces use the separate
candidate input
\[
 \mathbb P[\operatorname{Bin}(N,p)>Np]\ge p,
 \qquad N\ge1,\quad 0<p<1/3,
\]
with its weak closed-endpoint consequence. For equal weights,
Greenberg--Mohri~\cite[Theorem 1]{greenbergmohri},
Pelekis--Ramon~\cite[Theorem 1.1]{pelekisramon} and
Doerr~\cite{doerr} give quarter-probability or variance-dependent
lower bounds on their stated domains. Those displayed estimates do not
by direct substitution supply the full strict comparison with $p$:
at $N=4,p=3/10$ their applicable lower bounds are below $p$.
This does not rule out other deductions from those works.
A local proof of the full input used here is
\cite[Lemma~13, Appendix~A]{k4}: Doerr's binomial estimates treat the
unbounded range, and 234 exact critical-bias comparisons treat $N\le39$.
The five- and six-exceptional papers import this argument at its
candidate status. We do the same; later finite endpoint calculations
do not verify this analytic input.

The endpoint comparisons explain the progression of the inherited
cases. One exception uses an integral capacity ratio, splitting and a
reflected-mass product estimate~\cite{k1}. Two exceptions require
half-integer ratios and compare three conditional tails using a
binomial median~\cite{k2}. Three exceptions use two reflected pairs and
a one-third middle-tail bound~\cite{k3}; their small-support cases also
inherit the earlier support-seven candidate. Four exceptions introduce
a shifted fractional-threshold phase, retaining central compensation
and combining adjacent reflection with finite closure~\cite{k4}.
Five use a weighted Gaussian comparison where adjacent reflection alone
fails at genuine capacity points~\cite{k5}. Six retain the central-tail
excess to obtain an affine three-tail comparison~\cite{k6}. These are
cited restricted-family arguments, not an arbitrary-multiplicity theorem.

All six family inputs and the equal-binomial input retain provisional
candidate status. Their finite computations support their stated finite
premises; they do not verify every reduction or inherited analytic
argument. This subsection records the inherited inputs rather than their six complete proofs;
the common capacity and propagation argument is given next.
The support dependency table records exact editions, source identities,
phase bounds, finite scope and the examination actually performed.

\section{A common reduction, including flat minima}\label{sec:capacity}
We restate the reduction because its flat boundaries are load-bearing.
The following propagation fact concerns a fixed increasing event, not
a threshold that changes while the bias varies.
\begin{lemma}[Propagation]\label{lem:prop}
If $\mathcal A$ is an increasing event on finitely many independent bits,
$h(u)=\Pp_u(\mathcal A)$, and $h(t)\ge t$ for some $0<t\le u<1$, then
$h(u)\ge u$.
\end{lemma}
\begin{proof}
Variance tensorization and the pivotal-bit derivative formula give
$h(1-h)\le u(1-u)h'$. For a nonconstant event divide to obtain that
$\log(h/(1-h))-\log(u/(1-u))$ is nondecreasing. Its value at $t$
is nonnegative. Constant events are immediate.
\end{proof}

Fix $1\le m\le7$, $n\ge1$, positive original weights and bias
$\alpha\in(0,1/3)$. A coordinate exceeding $\alpha$ proves
\eqref{eq:strict} by its successful bit. Otherwise let $D$ contain
the subsets of original weight at most $\alpha$, so every singleton
belongs to $D$. Its capacity is
\[
 t=\min_{c\ge0,\,\sum c_i=1}\ \max_{S\in D}c(S).
\]
The simplex is compact. Convexity and averaging over permutations
within each class give a minimizing vector constant on each class.
Let $r_i\in\{0,\ldots,n\}$ be the greatest ordinary count in row $i$
of $D$, omitting absent rows. With exceptional/ordinary ratio $\rho$,
\begin{equation}\label{eq:F}
 t=\min_{0\le\rho\le\infty}F(\rho),\qquad
 F(\rho)=\max_{i:r_i\ge0}\frac{i\rho+r_i}{n+m\rho}.
\end{equation}
The original vector is feasible, and singleton inclusion gives
$1/(n+m)\le t\le\alpha<1/3$. Writing
$\lambda=m\rho/(n+m\rho)$ turns each row into
$i\lambda/m+(r_i/n)(1-\lambda)$, a finite convex maximum of affine
functions on $[0,1]$. Both zero-weight faces are therefore retained.

\begin{lemma}[Plateau-aware selector]\label{lem:selector}
If a minimizing face exists, choose one. Otherwise choose the left
endpoint of the minimizing interval. In the latter case its ratio $d$
is finite and positive, and, with $p=t$, there are active rows $k<j$ such that
\begin{equation}\label{eq:signs}
 k-mp<0\le j-mp.
\end{equation}
In particular $0\le k\le\lfloor(m-1)/3\rfloor$ and
\begin{equation}\label{eq:phase}
 d=\frac{r_k-r_j}{j-k}=\frac AB>0,\quad (A,B)=1,
 \quad B\le m-k,\quad R=r_k+kd,\quad d\le r_k\le n.
\end{equation}
Singleton inclusion gives $R\ge\max(1,d)$ and $p=R/(n+md)$.
\end{lemma}
\begin{proof}
The minimizing set of a finite convex piecewise-affine function is a
closed interval. At its leftmost interior point some active slope is
strictly negative: if all were nonnegative, moving slightly left either
lowers the maximum or gives an earlier minimizer. Some active slope is
nonnegative, since otherwise moving right lowers it. Inactive rows
remain below the maximum for sufficiently small movements. At an active
row the $\rho$ derivative has sign $i-mp$, proving \eqref{eq:signs}.
Since $mp<m/3$, the stated range of $k$ follows. Intersecting the two
active integer rows gives $(j-k)d=r_k-r_j\in\mathbb Z$.
As $d=A/B$ is reduced, $B\mid(j-k)$, hence $B\le m-k$, proving
\eqref{eq:phase}; $r_j\ge0$ and $j-k\ge1$
give $r_k=r_j+(j-k)d\ge d$.
\end{proof}

Zero active slopes are essential, not a convention about equality.
For seven exceptions, $n=7$ and row maxima $(5,3,2,0)$ give
\[
 F(\rho)=\frac{\max(5,\rho+3,2\rho+2,3\rho)}{7+7\rho}.
\]
Its minimum $2/7$ is attained on $[3/2,2]$. At the selected left
endpoint only rows zero and two are active, with negative and zero
slopes. Requiring opposite \emph{strict} signs would delete it.

Replace $D$ by the minimizing vector's full threshold profile,
$r_i^*=\min(n,\lfloor R-id\rfloor)$, omitting negative rows.
It contains $D$, while each original active integer equality survives.
Its strict winning family is contained in $D^c$. A bound at capacity
therefore gives $\Pp_t(D^c)\ge t$, and Lemma~\ref{lem:prop} gives the
original-bias bound. Minimizing faces use the equal-binomial input
stated in the inherited cases or, for $m=7$, the direct face arguments
of Section~\ref{sec:finite}. This reduction does not assert that
one enlarged endpoint table verifies every earlier paper's phases.

For $m=7$, \eqref{eq:phase} gives precisely three enclosing phases:
\begin{equation}\label{eq:domain}
\begin{array}{c|c|c}
 k&R=r+kd,\ 1\le r\le n&B\le7-k\\\hline
 0&R=r&7\\
 1&R=r+d,\ p>1/7,\ R\ge2d&6\\
 2&R=r+2d,\ p>2/7,\ R\ge3d&5.
\end{array}
\end{equation}
In phase two, $p<1/3$ gives $n>3r-d\ge2r$, hence $R<3n/2$.
In the other phases $R\le n$ or $R\le2n$. Thus the global bound
$R\le2n$ is inclusive. Flat $p=1/7,2/7$ remain in the selector;
we use no isolated weak-bias result to remove a strict-event obligation.

\section{The seven-case obstacle and retained pair}\label{sec:pair}
At an endpoint let
\[
 p=R/(n+7d)<1/3,\quad q=1-p,\quad z=pq,\quad
 X\sim\Bin(n,p),\quad Y\sim\Bin(7,p),
\]
independently, and set
$T_i=\Pp[X>\lfloor R-id\rfloor]$, $w_i=\binom7i p^iq^{7-i}$,
$H=\Pp[X+dY>R]=\sum_iw_iT_i$.

\subsection{Reflection at real thresholds}
Suppose $d\ge1$ and $R\ge\max(1,d)$. For $f_j=\Pp[X=j]$,
pairing consecutive factors in the binomial-mass ratio gives
\begin{equation}\label{eq:mass}
 \frac{f_j}{f_\ell}\ge
 \left(\frac{p(n+1-c)}{qc}\right)^{j-\ell},\qquad
 c=(\ell+j+1)/2\le(n+1)/2,\quad0\le\ell<j\le n.
\end{equation}
Indeed each pair about $c$ has product
$((n+1-c)^2-u^2)/(c^2-u^2)\ge((n+1-c)/c)^2$.
Thus $f_j\ge f_\ell$ when $c\le p(n+1)$.

Write $\kappa_i=\lfloor R-id\rfloor$. For $i\le3$, reflect each
$\ell\le\kappa_{7-i}$ to $j=\kappa_i+\kappa_{7-i}+1-\ell$.
If the lower cut is negative the comparison is immediate. Otherwise
the center is at most $R-7d/2+1$, with slack
\[
 p(n+1)-(R-7d/2+1)=7d(1/2-p)-q\ge5/2-6p>0.
\]
The largest partner is at most $2R-7d+1\le3R-7d<n$.
Hence $T_i+T_{7-i}\ge1$ for all four pairs. This also justifies
the discarded-excess comparison below; the useful retained bound
uses only the first three pair reflections.
The middle pair is handled separately by the elementary monotonicity
$T_4\ge T_3$, since $d>0$ decreases the conditional cut.
All centers are below $p(n+1)<(n+1)/2$. No integrality of $R$ was used.

\subsection{Why dropping every excess fails}
Pairing alone gives
\begin{align}\label{eq:basic}
H-p\ge{}&(q^7-p^7)T_0+z(q-p)\{7(1-3z+z^2)T_1\\
 &\hspace{6mm}+21z(1-z)T_2+35z^2T_3-(1+3z+10z^2)\}.\notag
\end{align}
This bound, which retains all four lower tails $T_0,\ldots,T_3$
and discards their pair excesses, is still insufficient on genuine
capacity minima. For $n=5L,d=2L,R=6L,p=6/19$, $L\ge1$, the full
row profile is $(5L,4L,2L,0,\text{absent},\ldots)$, and
\[
 F(\rho)=\frac{\max(5L,\rho+4L,2\rho+2L,3\rho)}{5L+7\rho}
\]
has its unique minimum at $\rho=2L$. Its active rows one, two, three
have signs negative, negative, positive. As $L\to\infty$,
$T_1,T_2\to0$, $T_3\to1$, and $T_4=\cdots=T_7=1$.
For example, Chebyshev bounds are
$T_1\le195/(1058L)$ and $T_2\le195/(32L)$.
The right side of \eqref{eq:basic} tends to
$-34231470/893871739$, while the actual $H-p$ tends to
$65424450/893871739>0$. This defeats the sufficient bound, not the
mean-tail assertion. It shows why discarding the middle-pair contribution loses too much.

\subsection{The useful coefficient is a sum}
In deriving the useful bound, reflect only the outer pairs
$(0,7),(1,6),(2,5)$. For the middle pair use
\[
 w_3T_3+w_4T_4\ge(w_3+w_4)T_3.
\]
This is a monotonicity step; no central self-reflection or
$T_3\ge1/2$ premise is needed here.
Define
\[
 D_1=w_1-w_6,\quad D_2=w_2-w_5,\quad C=w_3+w_4=35z^3,
 \qquad K=w_5+w_6+w_7-p.
\]
Then
\begin{equation}\label{eq:retained}
 H-p\ge(w_0-w_7)T_0+K+D_1T_1+D_2T_2+CT_3.
\end{equation}
The middle coefficient is $w_3+w_4$, not $w_3-w_4$.
All tail coefficients are positive, and $D_1+D_2+C\le1$.
This grouping of two middle tails is the odd-multiplicity variant
of the inherited central-compensation strategy.

\section{Analytic closure outside a finite remainder}\label{sec:analytic}
We use two precisely scoped published estimates. Doerr's Theorem 10
in arXiv v4~\cite{doerr} gives
\begin{equation}\label{eq:doerr}
 \Pp[X>np]\ge1/4\quad(np\ge\log(4/3),\ 0<p<1).
\end{equation}
Schulz's Theorem 1~\cite{schulz} is uniform for every real $s$:
\begin{equation}\label{eq:normal}
 \left|\Pp[X\le s]-\Phi\left(\frac{s-np}{\sqrt{npq}}\right)\right|
 <\delta:=\frac{41}{100}\frac{p^2+q^2}{\sqrt{npq}}.
\end{equation}
The original constant $(\sqrt{10}+3)/(6\sqrt{2\pi})$ is below $41/100$.
In the printed Theorem 1 (printed page 1; PDF page 11), the numerator
is $p^2+q^2$, with no square root over it; the support records the
page-image examination.
Since $X>\lfloor s\rfloor$ is exactly $X>s$, evaluation at the real
cut introduces no extra floor penalty. Put $x=d/\sqrt{nz}$ and
$Q=1-\Phi$.

\begin{lemma}[Low bias]\label{lem:low}
For $n\ge7,d\ge1,R\ge\max(1,d)$ and $p=R/(n+7d)\le1/7$,
$H>p$.
\end{lemma}
\begin{proof}
$R(n+7)-(n+7d)=n(R-1)+7(R-d)\ge0$, so
$np\ge n/(n+7)\ge1/2>\log(4/3)$. The $T_1$ cut is
$np+(7p-1)d\le np$, giving $T_1\ge1/4$.
Self-reflection at $T_2$ has slack $(2-7p)d-q\ge1-6p>0$.
When its cut $\kappa_2$ is nonnegative, the largest reflected partner
is $2\kappa_2+1\le2R-4d+1$, and
\[
 n-(2R-4d+1)\ge5R-3d-1\ge2d-1>0,
\]
using $n\ge7R-7d$ and $R\ge d$; otherwise the tail is one.
Thus $T_3\ge T_2\ge1/2$. Substitution in \eqref{eq:basic} yields
$H-p\ge z(q-p)(3+9z-5z^2)/4>0$.
\end{proof}

\begin{lemma}[Retained-pair Gaussian comparison]\label{lem:gaussian}
For $n\ge128,d\ge1,R\ge\max(1,d)$ and $1/7\le p<1/3$, $H>p$.
\end{lemma}
\begin{proof}
For $2/7\le p<1/3$ drop $T_0,T_1$ in \eqref{eq:retained}.
Writing $v=7p-2$, $\omega=3-7p$, the Gaussian expression is
\[
 E=K+D_2Q(vx)+C\Phi(\omega x),\qquad H-p\ge E-(D_2+C)\delta.
\]
Here $\omega\ge2v\ge0$. For $v>0$, the ratio of the positive to negative
derivative terms is
$C\omega/(D_2v)\exp(-(\omega^2-v^2)x^2/2)$, decreasing in $x$.
The derivative changes sign at most from positive to negative, so
\begin{equation}\label{eq:uppermin}
 E\ge\min\{K+(D_2+C)/2,\ K+C\}.
\end{equation}
When $v=0$ the expression increases; $K+C$ is still a lower bound
on its infinite endpoint, not an assertion of its exact limit.
The exact polynomial bounds in Table~\ref{tab:polys} give both margins
$>7/200$ and $D_2+C<2/3$. Since $z>1/5$ and $p^2+q^2<3/5$,
\[
 (D_2+C)\delta<\frac{41}{50\sqrt{5n}}<\frac{41}{1250}
 \quad(n\ge128),
\]
using $\sqrt{640}>25$. Hence $H-p>11/5000$.

For $1/7\le p\le2/7$, retain $D_1T_1$ and set
$u=7p-1$, $v=2-7p$, $\omega=3-7p$, $\tau=Q(ux)\in[0,1/2]$.
Now $H-p\ge E-\delta$, where
$E=K+D_1\tau+D_2\Phi(vx)+C\Phi(\omega x)$.
On $[1/7,3/14]$, $v,\omega\ge u$, so
\[
 E\ge K+D_2+C+(D_1-D_2-C)\tau
 \ge\min\{K+D_2+C,\ K+(D_1+D_2+C)/2\}.
\]
On $[3/14,2/7]$, $v\ge0$ and $\omega\ge u$, so
\[
 E\ge K+D_2/2+C+(D_1-C)\tau
 \ge\min\{K+D_2/2+C,\ K+(D_1+D_2+C)/2\}.
\]
In each case the lower bound is affine in $\tau\in[0,1/2]$,
so its minimum is at an endpoint. These bounds use
$\Phi(vx),\Phi(\omega x)\ge1-\tau$ in the first chamber, and
$\Phi(vx)\ge1/2$, $\Phi(\omega x)\ge1-\tau$ in the second.
All margins in the table exceed $1/10$. Since $z>3/25$ and
$p^2+q^2<4/5$, $\delta<41/(25\sqrt{3n})<41/475$ at $n\ge128$,
using $\sqrt{384}>19$. Thus $H-p>13/950$.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}\toprule
Polynomial & Bias interval & Certified coefficient bound\\\midrule
$K+(D_2+C)/2$ &$[2/7,1/3]$ &$\min\beta=29220/823543$\\
$K+C$ &$[2/7,1/3]$ &$\min\beta=28870/823543$\\
$D_2+C$ &$[2/7,1/3]$ &$\max\beta=476/729$\\
$K+(D_1+D_2+C)/2$ &$[1/7,2/7]$ &$\min\beta=137475/823543$\\
$K+D_2+C$ &$[1/7,3/14]$ &$\min\beta=98610/823543$\\
$K+D_2/2+C$ &$[3/14,2/7]$ &$\min\beta=10606893/105413504$\\\bottomrule
\end{tabular}
\caption{Exact degree-seven Bernstein bounds. They certify entire bias
intervals, not sampled endpoint values.}\label{tab:polys}
\end{table}

For clarity, the certificate inference is elementary. Transform
$p=a+(b-a)t$ and write $P=\sum_{j=0}^7h_jt^j$. Its Bernstein
coefficients are
\[
 \beta_k=\sum_{j=0}^k h_j\frac{\binom{k}{j}}{\binom7j},\qquad
 P=\sum_{k=0}^7\beta_k\binom7k t^k(1-t)^{7-k}.
\]
The basis is nonnegative and sums to one on $[0,1]$. The full rational
vectors, separate transformations and a witness checker by exact
degree-seven interpolation are retained in the support. This certifies
these polynomial inequalities, not the whole analytic proof.

\begin{lemma}[Small ratios]\label{lem:small}
For $n\ge100$, $0\le d<1$, $R\ge1$ and $p=R/(n+7d)\in(0,1/3)$,
$H>p$.
\end{lemma}
\begin{proof}
Condition in \eqref{eq:normal}. Since $|\Phi''|<1/4$,
$\Phi(t)\ge1/2+\phi(0)t-t^2/8$. The random argument
$(Y-7p)d/\sqrt{nz}$ has mean zero and variance $7d^2/n$, giving
\[
 H\ge1/2-7d^2/(8n)-\delta.
\]
The quadratic loss is $<7/800$. If $p\ge1/7$, then
$\delta\le1517/(700\sqrt{6n})<1517/16800$, using $\sqrt6>12/5$.
Thus $H>1/3$. If $p\le1/7$ and $np\ge4$, then
$npq\ge24/7>(9/5)^2$, so $\delta<41/180$ and
$H>1/2-7/800-41/180>1/7$.

If $np<4$, then $p<4/n\le1/25$ and $1\le R<4+28/n<5$.
Let $k=\lfloor R\rfloor\in\{1,2,3,4\}$, $j=k+1$ and
$p_0=k/(n+7)$. We have $p\ge p_0$ and $np\le R<j$.
The mass at $j$ increases with bias up to $j/n$, and $X=j$ always wins.
Using at most five falling-factorial factors gives
\[
 H\ge\Pp_p[X=j]\ge\Pp_{p_0}[X=j]
 >\frac{k^{k+1}}{(k+1)!3^k}\left(\frac{n-4}{n+7}\right)^5
 >\frac{64}{1215}>\frac1{25}>p.
\]
Indeed $n\log(1-p_0)\ge-nk/(n+7-k)>-k$, $e<3$,
the four-$k$ minimum is $128/1215$, and
$(n-4)/(n+7)\ge96/107>8/9$, with $(8/9)^5>1/2$.
The argument includes $d=0$, with zero mixture variance.
\end{proof}

\section{Complete finite closure and composition}\label{sec:finite}
The lemmas cover every positive endpoint for $n\ge128$.
For $7\le n\le127$ form all three phases \eqref{eq:domain} with
$1\le A\le Bn$, $(A,B)=1$, $1\le r\le n$; require the stated
global/phase bounds and a strict-negative/nonnegative active pair in
the full capped profile. Deduplicate exact $(n,A/B,R)$ across every
phase. Phase zero and phase two can overlap even at $B=2$.
Every selected endpoint is included: Lemma~\ref{lem:selector} gives
$B\le7-k$, $d\le n$ and $1\le r\le n$, and its two active rows
survive in the full capped profile. Thus the literal union encloses
all selected endpoints before exclusions. The owner correspondence
only verifies the primary generator's optimization.
Exclude only $d\ge1,p\le1/7$ and $d<1,n\ge100$, justified above.

For integer encoding $s=Br+kA$, $M=Bn+7A$, the winning event is
$Bj+Ai>s$. The exact numerator and comparison are
\begin{align}
 N={}&\sum_{i=0}^7\binom7i s^i(M-s)^{7-i}
 \sum_{\substack{0\le j\le n\\Bj+Ai>s}}
 \binom nj s^j(M-s)^{n-j},\notag\\
 H\ge p&\quad\Longleftrightarrow\quad N\ge sM^{n+6}.
 \label{eq:integer}
\end{align}
One generator uses the smallest active negative row as a canonical
owner; the other literally forms the three-phase union and a per-$n$
set. Their separately written kernels use powers/prefix tails and
integer recurrences/suffix tails. The reduction above, not a successful
run alone, explains completeness. The accompanying report gives the
owner correspondence and exact active/capped-row tests.

\begin{table}[ht]\centering
\begin{tabular}{@{}lr@{}}\toprule
Complete selected candidates & 871,961\\
Low-bias exclusions & 118,430\\
Small-ratio exclusions & 25,574\\
Residual comparisons in each full run & 727,957\\
Failed comparisons / equality cases & 0 / 0\\\bottomrule
\end{tabular}
\caption{The complete finite remainder for ordinary multiplicity
$7\le n\le127$.}\label{tab:finite}
\end{table}
All 121 ordinary-multiplicity units agree on canonical residual input
and exact output digests, counts, exclusions, minima, argmins and ties.
The finite minimum ratio is
$1409261711421509375/1152921504606846976$, uniquely at
$(n,A,B,s)=(9,1,1,5)$, an equal sixteen-weight point with bias $5/16$.
This is a residual-set minimum, not a sharp bound for arbitrary
original weights. Full source bindings, controls and witnesses are
subordinate to the verification report.

\begin{proof}[Proof of the new seven-exceptional case]
For $n\le6$ exchange the classes and use the inherited $K_n$ result
with seven ordinary coordinates. For $n\ge7$, a positive minimizing
endpoint is covered by the analytic lemmas or Table~\ref{tab:finite}.
For minimizing faces with $n<128$, use the inherited equal-binomial
input. For $n\ge128$ the $n$-equal face follows from
Lemma~\ref{lem:small} at $d=0$ and its actual singleton capacity $np\ge1$.
The seven-equal face has capacity $m_0/7$, $m_0=1$ or $2$;
direct binomial expansion gives strict mean-tail gaps
$99366/823543$ and $28870/823543$, respectively.
Containment and Lemma~\ref{lem:prop} give \eqref{eq:strict} for the
original weights. Equal/zero original cases use the same binomial
inputs or face arguments. Finally, at fixed weights as $p$ increases
to $1/3$, finite support makes $\{Z>p\}$ eventually equal to
$\{Z\ge1/3\}$; polynomial continuity gives \eqref{eq:weak}.
The zero-bias weak claim is immediate.
\end{proof}

Theorem~\ref{thm:union} now combines this argument with the explicitly
inherited one- through six-exceptional candidate conclusions. The
consolidation does not add verification to those earlier proofs merely
by citing them together.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The supported class is the union $1\le m\le7$, not all two-valued
vectors. Its new positive unequal part begins with two classes of
size at least seven. The middle-tail grouping uses the seven-bit
coefficients; it does not remove the general-pairing obstruction.
No global positive surplus or strict endpoint at $p=1/3$ is claimed.
The principal benefit of this synthesis is an exposed common reduction
and a comparison of the inherited compensation steps and their
seven-case parity variant.
All cited published editions remain unchanged.

\paragraph{Research standard, status and verification.}
The \emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2~\cite{aimr}, is the author's
own published research and verification protocol, not external
accreditation. The consolidated theorem, new seven-case argument and
inherited family/binomial inputs retain candidate status. Written
proof, participating examinations, exact polynomial certificates and
two complete exact finite runs support the stated scopes. Complete
mechanical or qualified human examination of the load-bearing analytic
and inherited arguments is still missing for established status.
The matching \file{PUBLIC_RESEARCH_ASSURANCE_RECORD.md} and
\file{VERIFICATION_REPORT.md} map every claim to its evidence and limits.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with derivation, programming, source assessment,
participating scrutiny and exposition. Earlier papers' AI reviews carry
only at their actual credited scopes; no earlier review is relabelled
as examination of this manuscript. Robert Barritz directed scope and
checking and retains release and correction responsibility. No qualified
human mathematical examination or formal verification of this work is
recorded; AI examination does not demonstrate human understanding.
Claude (Anthropic) provided adversarial AI review of the common
reduction and new seven-exceptional argument in Revision R1;
the inherited proofs were outside its examined scope. Detailed provider/context/specification exposure is in
the support.

\paragraph{Tools and computational resources.}
The new decisive finite checks use Python standard-library integer
arithmetic; polynomial witnesses use exact fractions. LaTeX produces
the article. The analytic normal estimates have explicit rigorous
error bounds. Full replay needs no solver, theorem prover, accelerator
or external AI service; the guarded Windows launch requirements and
measured local resources are recorded in the report. AI-service
inference resources were not measured.

\paragraph{Reproducibility and supporting material.}
The accompanying archive is
\file{two_valued_seven_support_v1.zip}, Version 1 (internal preparation
R2). Its entry guide is
\file{README.md}, with the Verification and Reproducibility Report in
\file{VERIFICATION_REPORT.md}. Quick identity/record and polynomial
checks are distinguished from the two decisive full regenerations in
\file{k7_finite}. Earlier proof sources and their version-specific
DOIs are identified in \file{INHERITED_DEPENDENCIES.md}.
Inspection does not require private conversations. Package identity
checks and participating review do not substitute for mathematical
coverage.

\paragraph{Reuse and declarations.}
Original material is offered under CC0 1.0 Universal. Cited and other
third-party material retains its applicable rights. No right to
redistribute a cited source is inferred from its inspection.

\paragraph{Corrections.}
Reports may be submitted to Robert Barritz through
\url{https://tally.so/r/XxVr7O},
identifying this edition and the affected statement. Released editions
will be preserved, with substantive corrections linked to their
affected versions. The support records the correction process.

\end{document}